\documentclass[11pt]{article}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,hmargin=1.07in,vmargin=1in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite roots of permutations with independent quantum loss},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A} \newcommand{\J}{\mathcal J} \newcommand{\HH}{\mathcal H}
\newcommand{\K}{\mathsf S}  \newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\diag}{\operatorname{diag}} \newcommand{\Span}{\operatorname{span}}
\newcommand{\ket}[1]{\lvert #1\rangle} \newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\vac}{\Omega} \newcommand{\C}{\mathbb C} 
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hxm}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{Finite roots of permutations with independent quantum loss}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can the same quantum channel, applied several times, implement a permutation of finite registers followed by independent loss? For equal finite ladders of dimension at least two and survival probabilities strictly between zero and one at every site, we give a necessary and sufficient condition for each positive integer root order. The site permutation must have a permutation root, and the logarithmic losses must be sums of translates of one nonnegative vector along that root. No product structure is assumed of the prospective channel. The spans of Kraus words of lengths equal to the root order and twice that order have the same dimension. After normalization by an invertible Kraus operator these spaces are nested, forcing that operator to preserve the lowering algebra by conjugation. Trace preservation then makes the induced weighted permutation on vacuum-to-excitation coherences contractive. Conversely, every feasible loss schedule gives an explicit channel root. For a uniformly lossy full cycle the admissible orders are precisely those coprime to the cycle length. With unequal losses on a full cycle only finitely many orders are possible. Two three-site examples have exactly two and zero nontrivial root orders, respectively.
\end{abstract}

\section{The question}
Consider a three-qubit device that sends site 1 to site 2, site 2 to site 3,
and site 3 to site 1. Each output then undergoes amplitude damping with the same survival probability $\eta$, strictly between zero and one. Taking the route in the opposite direction and using the square root of the survival probability gives a channel whose square is the device. What about a cube root? On the vacuum and one-excitation subspace, a unitary cube root of the cycle on the excitations, followed by loss with survival $\eta^{1/3}$, gives a cube root of the restricted channel. On the full three-qubit register, no quantum channel solves it.

A root here means one completely positive trace-preserving (CPTP) map repeated on the \emph{same} register. The equality holds on the full matrix algebra. There is no prescribed Kraus representation, locality, covariance or excitation conservation for the root. In particular, disproving existence within a parametrized family of lossy permutations would not answer the question. The proof below shows how the algebra of losses at the \emph{endpoint} forces a permutation on just enough of \emph{any} root to decide existence.

Let $N\geq1$ and $2\leq d<\infty$ be integers, and put $\HH=(\C^d)^{\otimes N}$. Write $\ket{0},\ldots,\ket{d-1}$ for each ladder basis. Pure loss with survival $\eta$ is the channel $\Lambda_{\eta,d}$ of \eqref{eq:kraus} below. Write $\Ad_U(X)=UXU^*$, and let $U_\pi$ send the content of site $j$ to site $\pi(j)$. The corresponding permutation matrix satisfies $P_\pi e_j=e_{\pi(j)}$. Parameter vectors are labeled by the \emph{output} site. For $\gamma\in(0,\infty)^N$ the channel of interest is
\begin{equation}\label{eq:target}
 \Phi_{\gamma,\pi}
   =\left(\bigotimes_{i=1}^N\Lambda_{e^{-\gamma_i},d}\right)\circ\Ad_{U_\pi}.
\end{equation}
We use the same notation at $\gamma_i=0$ when constructing intermediate channels. No such site is allowed at the endpoint in the theorem.

\begin{theorem}[Finite-root existence]\label{thm:main}
For $m\geq 1$ an integer, the channel \eqref{eq:target} is the $m$th power of a CPTP map on $\mathcal B(\HH)$ if and only if there exist $\sigma\in S_N$ and $x\in[0,\infty)^N$ such that
\begin{equation}\label{eq:criterion}
 \sigma^m=\pi,\qquad \gamma=S_{\sigma,m}x,\qquad
 S_{\sigma,m}=\sum_{h=0}^{m-1}P_\sigma^h .
\end{equation}
When these conditions hold, $\Phi_{x,\sigma}$ is one such root.
\end{theorem}

The two conditions describe the destination of each site and the attenuation it accumulates. The second is an ordinary linear feasibility problem once $\sigma$ is specified. Enumerating all candidate permutations is finite, but no efficiency claim in $N$ is made. The result classifies existence, not the set of channels realizing a root. In particular, it does not say that the root is unique, has the Kraus rank of the endpoint, or must itself be a product of losses after a permutation.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.97\linewidth]{figures/orders.pdf}
\caption{Root orders for the same three-cycle with three different loss profiles. A filled circle means a same-register CPTP root exists; a cross means none exists. The last column gives the rule beyond the displayed orders. All three admit $m=1$. See Section~\ref{sec:orders} for the exact tests.}\label{fig:orders}
\end{figure}

Section~\ref{sec:loss} identifies the algebra seen by the Kraus operators of the endpoint. Section~\ref{sec:words} transfers this algebra to a root without requiring a lower bound on $m$. Section~\ref{sec:rigidity} reads the action on the one-excitation coherences and proves the theorem. Sections~\ref{sec:orders} and~\ref{sec:controls} give exact order sets and show why the full-register hypothesis matters.

\paragraph{Related results.}
Restricted root orders are already familiar in the theory of CP maps. Bhat, Hillier, Mallick and Vijaya Kumar~U exhibit a unital CP map on two-by-two matrices with odd-order but no even-order roots \cite[Example~3.10]{bhat}. De las Cuevas, Schuch, P\'erez-Garc\'ia and Cirac illustrate refinements of transfer channels with different divisibility properties \cite[Examples~7--9]{cuevas}. In their antiferromagnetic example the cyclic obstruction is visible in the peripheral spectrum. In contrast, the uniformly lossy cycle has only one peripheral eigenvalue. Indeed, order the matrix units by the sum $q$ of their ket and bra occupation numbers. Jumps strictly lower $q$; the diagonal block at $q$ is a permutation scaled by $e^{-gq/2}$ for common log loss $g>0$. Only the vacuum block at $q=0$ survives on the unit circle. Here the missing roots are detected by the algebra of lowering operators. The question also differs from autonomous embeddability of noisy permutations or gates \cite{gladden,gladden2}: if $F=e^{tL}$ for a time-independent Lindblad generator, then $e^{tL/m}$ is a channel root for every $m$. Ruling out such a generator does not decide any prescribed finite order. Indeed, the earlier routing paper already constructs roots for uniform loss at orders coprime to the permutation order \cite[Sec.~9.4, Eq.~(72)]{gladden}. What was missing there was necessity for arbitrary CPTP roots and an exact allocation test for unequal losses.

The arithmetic in \eqref{eq:criterion} has a classical counterpart. Consider a chain with one absorbing state: an excitation follows its prescribed route with the given survival probability and otherwise enters the absorbing state. Its stochastic roots obey the same allocation test. The transient block of a root is substochastic and has a nonnegative inverse; Ding and Rhee's characterization of matrices with nonnegative inverses then makes it a positively weighted permutation \cite[Theorem~5.1]{ding}. The chain criterion is a consequence, not the theorem stated there. Pouyanne gives the cycle-count criterion for permutation powers \cite[Sec.~2]{pouyanne}; Tam and Huang study nonnegative monomial square roots \cite{tam}, and McDonald and Paparella treat eventually nonnegative roots of imprimitive irreducible matrices \cite[Corollary~3.5]{mcp}. These matrix results do not force a quantum root to preserve the site coherences. That implication on the full tensor product is the content of Proposition~\ref{prop:coh}.

The word-span argument also has a specific precedent. In proving an injectivity-length bound, P\'erez-Garc\'ia, Verstraete, Wolf and Cirac show that, with an invertible generator, a plateau in exact-length word dimensions persists \cite[Appendix~A, proof of Proposition~2]{pg}. Sanz et al.\ use word spans for their quantum Wielandt inequality \cite{sanz}. Here the endpoint spans are translates of a proper algebra, not the full matrix algebra. For this loss model, the normalized lowering algebra already appears in \cite[Eq.~(55)]{gladden}; the low-excitation realization in Section~\ref{sec:controls} likewise specializes \cite[Sec.~9.3, Eq.~(71)]{gladden}. For the first-degree calculation, Choi and Suh prove that graded automorphisms of the corresponding integral truncated ring permute its generators up to sign, preserving their exponents \cite[Lemma~2.2]{choisuh}. Lemma~\ref{lem:mono} uses the same nilpotence argument on the first radical quotient over $\C$, where the coefficients can be arbitrary nonzero scalars.

A related distinction concerns multiplicative domains. M.-D.\ Choi characterizes equality in the one-sided Schwarz inequality for a unital 2-positive map as multiplicativity on the right \cite[Theorem~3.1]{choischwarz}. For unital trace-preserving CP maps, Rahaman treats composition and stabilization of the \emph{two-sided} domain \cite[Lemma~2.3 and Theorem~2.5]{rahaman}; Jaques and Rahaman prove tensor splitting for that domain and its stabilized form \cite[Theorem~2.3 and Corollary~2.4]{jaques}. A contemporaneous preprint of Seifnashri and Shao gives the two-sided composition argument for trace-preserving unital CP maps in a spin-chain setting \cite[Appendix~B.3, Eqs.~(B.8)--(B.9)]{seif}. Those composition and tensor formulas do not identify the nonselfadjoint lowering algebra of the loss adjoint: a one-sided adaptation using faithfulness in place of trace preservation would be a further argument, not a result stated in those papers.

\section{The Kraus span of independent loss}\label{sec:loss}
Let
\[
 a=\sum_{k=1}^{d-1}\sqrt{k}\,\ket{k-1}\bra{k},\qquad n=a^*a.
\]
The finite ladder pure-loss channel uses the usual attenuator Kraus operators \cite{loss}, restricted to this invariant cutoff. For $0<\eta\leq1$, set
\begin{equation}\label{eq:kraus}
 \Lambda_{\eta,d}(X)=\sum_{l=0}^{d-1}L_l(\eta)X L_l(\eta)^*,\qquad
 L_l(\eta)=\sqrt{\frac{(1-\eta)^l}{l!}}\;\eta^{n/2}a^l .
\end{equation}
At $\eta=1$ the surviving term is $L_0=I$. On $\ket{k}$ the $l$th term sends nothing if $k<l$ and otherwise has amplitude
$\binom{k}{l}^{1/2}(1-\eta)^{l/2}\eta^{(k-l)/2}$ to $\ket{k-l}$. The sum of squared amplitudes is one for every $k$, and the $L_l^*L_l$ are diagonal. Thus \eqref{eq:kraus} is trace preserving. Composition gives
\begin{equation}\label{eq:losscomp}
 \Lambda_{\theta,d}\circ\Lambda_{\eta,d}=\Lambda_{\theta\eta,d}.
\end{equation}
Indeed, $L_r(\theta)L_l(\eta)$ for $s=r+l<d$ is proportional to $L_s(\theta\eta)$. For $\theta\eta<1$ the squared proportionality factor is
$\binom{s}{l}(1-\eta)^l[\eta(1-\theta)]^r/(1-\theta\eta)^s$.
These factors sum to one at fixed $s$ by the binomial theorem. Products with $s\geq d$ vanish. The remaining case is the identity channel.

Let $a_i,n_i$ act on site $i$. Consider the unital matrix algebra
\begin{equation}\label{eq:alg}
 \A=\C[a_1,\ldots,a_N]\simeq
 \C[z_1,\ldots,z_N]/(z_1^d,\ldots,z_N^d).
\end{equation}
The commuting generators satisfy the indicated relations. This is an algebra over $\C$, not closed under adjoints. The monomials with each exponent less than $d$ are linearly independent: on $\ket{d-1}^{\otimes N}$ they give nonzero multiples of distinct basis vectors. The ideal $\J=(a_1,\ldots,a_N)$ consists of the elements with zero constant coefficient. Every product of more than $N(d-1)$ elements of $\J$ vanishes. Each $C\in\A$ has the form $cI+Q$ with $Q\in\J$. If $c\ne0$, the finite geometric series for $(I+Q/c)^{-1}$ is in $\A$. If $c=0$, $C$ is nilpotent. In particular the nonunits of $\A$ form the linear subspace $\J$.

For a CP map $F$ let $\K(F)$ be the complex span of its Kraus operators. Vectorizing a Kraus representation makes the Choi matrix a sum of outer products of the resulting vectors. The range of that sum is their span, so $\K(F)$ does not depend on the representation. If $V,W$ are matrix subspaces, write $VW=\Span\{vw:v\in V,w\in W\}$. The products of Kraus families give
\begin{equation}\label{eq:words}
 \K(F\circ G)=\K(F)\K(G).
\end{equation}
These are spaces of operators on $\HH$, not spaces of products $K_i^*K_j$.

Set $K=\bigotimes_i(e^{-\gamma_i})^{n/2}$ and $R=K U_\pi$. The Kraus family of \eqref{eq:target} is obtained by multiplying each tensor product of the local operators in \eqref{eq:kraus} on the right by $U_\pi$. Its no-loss operator $R$ is invertible. Every tensor product of local jump counts occurs with a nonzero coefficient because $0<e^{-\gamma_i}<1$ for every $i$. Hence
\begin{equation}\label{eq:coset}
 \K(\Phi_{\gamma,\pi})=K\A U_\pi=R\A,\qquad R\A R^{-1}=\A .
\end{equation}
For the second equality, permutation conjugation just relabels the generators and $K$ conjugates each lowering operator to a nonzero scalar multiple of itself. In particular $(R\A)(R\A)=R^2\A$. Squaring has not enlarged the dimension of the Kraus span, though it generally changes the span as a subspace of matrices.

\section{Passing the endpoint algebra to a root}\label{sec:words}
\begin{lemma}[The plateau between two endpoint powers]\label{lem:words}
Suppose $\K(F)=R\A$ with $R$ invertible and $R\A R^{-1}=\A$, where $\A$ is as in \eqref{eq:alg}. If $G$ is CP and $G^m=F$ for $m\geq1$, any Kraus family of $G$ contains an invertible operator $B$. One can choose such a $B$ with
\[
 B\A B^{-1}=\A,\qquad \K(G)\subseteq B\A,\qquad
 B^m=Rb\quad\text{for a unit }b\in\A.
\]
\end{lemma}
\begin{proof}
Write $W=\K(G)$ and $W^0=\C I$. All length-$m$ Kraus words belong to $R\A$, whose singular elements are exactly the proper linear subspace $R\J$. If all the words were singular, their span $W^m$ would lie in $R\J$. But $W^m=\K(F)=R\A$ by \eqref{eq:words}. Choose an invertible word. Each factor of that word is invertible; choose one of them as $B$. This is a member of the given root family, not an invertible linear combination or a postulated no-loss trajectory for the root. Now $B^m\in R\A$ and is invertible, whence $B^m=Rb$ with $b$ a unit.

Define $V_k=B^{-k}W^k$ for $k\geq0$, and $W_0=B^{-1}W$. Since $BW^k\subseteq W^{k+1}$, the spaces $V_k$ are nested. On the other hand, appending a factor on the right gives
\[
  V_{k+1}=(B^{-1}V_k B)W_0,\qquad I\in W_0.
\]
At $k=m$ one has $V_m=b^{-1}\A=\A$. Moreover $W^{2m}=R^2\A$ by the endpoint normalization, so $\dim V_{2m}=\dim V_m$. As $m+1\leq2m$, nesting yields $V_{m+1}=V_m$. The recurrence gives $B^{-1}\A B\subseteq\A$ and equality follows because conjugation is an invertible linear map. Finally $V_1\subseteq V_m$ gives $W\subseteq B\A$. No assumption on $\dim W$ was used.
\end{proof}

This is the reason no threshold on $m$ appears. Instead of waiting for Kraus words of unknown growth rate to span a prescribed space, one knows the dimension at both $m$ and $2m$. The assertion that an invertible word exists is special as well: in a general matrix subspace singular elements need not constitute a subspace.

\par\smallskip\noindent\begin{minipage}{\linewidth}
\centering
\includegraphics[width=0.97\linewidth]{figures/word-spans.pdf}
\captionsetup{hypcap=false}\captionof{figure}{The plateau need not begin at the first step. For the four-qubit square root of Section~\ref{sec:controls}, the computed Kraus word dimensions at $k=0,\ldots,4$ are $1,4,16,16,16$. The shaded interval marks the endpoint $m$ through $2m$, where Lemma~\ref{lem:words} uses equality of dimensions. Only the integer lengths represent word spaces.}\label{fig:span}
\end{minipage}\par\smallskip

\section{What a root does to an elementary coherence}\label{sec:rigidity}
Let $\ket{\vac}=\ket{0}^{\otimes N}$, and write $\ket{j}=a_j^*\ket{\vac}$ for the normalized excitation at site $j$. Let $E=\Span\{\ket{j}:1\leq j\leq N\}$ and $H_1=\C\ket{\vac}\oplus E$.

The following elementary calculation concerns the same truncated polynomial algebra used in the autonomous obstructions \cite{gladden,gladden2}; for the general automorphism theory of finite monomial algebras see D\'iaz et al.~\cite{diaz}.

\begin{lemma}[First degree]\label{lem:mono}
Every $\C$-algebra automorphism of $\A$ acts on $\J/\J^2$ by an invertible monomial matrix in the basis of the $a_i$. In particular the $B$ of Lemma~\ref{lem:words} satisfies, for some $\sigma\in S_N$ and nonzero complex $\alpha_i$,
\begin{equation}\label{eq:mono}
 Ba_iB^{-1}=\alpha_i a_{\sigma(i)}\pmod {\J^2}.
\end{equation}
\end{lemma}
\begin{proof}
An automorphism preserves the ideal of nonunits $\J$ and its square, so its first-degree matrix is invertible. Fix a generator and write its image $u=\sum_j c_j a_j+Q$, $Q\in\J^2$. Since $a_i^d=0$, also $u^d=0$. In degree $d$, terms involving $Q$ do not contribute. For $j\ne k$ the monomial $a_j^{d-1}a_k$ survives in \eqref{eq:alg}, and its coefficient is $d c_j^{d-1}c_k$. Hence if $c_j\ne0$ then $c_k=0$ for all $k\ne j$. This applies also at $d=2$, when the mixed coefficient is $2c_jc_k$. Invertibility forces exactly one nonzero entry in each row and column.
\end{proof}
The nilpotence relation at each \emph{separate} physical site rules out arbitrary linear mixing. Keeping only a total excitation cutoff would change the algebra and invalidate this step.

The joint kernel of $\J$ on $\HH$ is the vacuum line, and the joint kernel of $\J^2$ is $H_1$. To check the latter statement, every product of two lowering operators kills $H_1$. For any basis vector of total occupation at least two, choose two occupied quanta and lower at their sites, with repetitions permitted. For a fixed lowering monomial distinct surviving inputs give distinct basis outputs, so no coefficient of such a vector in a joint-kernel element can be canceled. The same argument with one lowering proves the vacuum assertion. Thus a normalizer $B$ preserves both joint kernels, as does $B^{-1}$. Write $B\ket{\vac}=b_0\ket{\vac}$ with $b_0\ne0$. Apply $(Ba_iB^{-1})B=Ba_i$ to $\ket{j}$ and use \eqref{eq:mono}. Since $\J^2B\ket{j}=0$, comparison of vacuum coefficients gives
\[
    \alpha_i\bra{\sigma(i)}B\ket{j}=b_0\delta_{ij}.
\]
It follows that $B$ induces $b_0 T$ on $H_1/\C\ket{\vac}$, where $T\ket{j}=\alpha_j^{-1}\ket{\sigma(j)}$ under the identification of this quotient with $E$.

\begin{proposition}[Coherence block]\label{prop:coh}
If $G$ is a CPTP root of $\Phi_{\gamma,\pi}$, the space of coherences
$\{\ket{v}\bra{\vac}:v\in E\}$ is invariant under $G$. On it $G$ acts by an invertible monomial contraction $T$, and
\begin{equation}\label{eq:power}
 T^m=\diag(e^{-\gamma_1/2},\ldots,e^{-\gamma_N/2})P_\pi .
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:words} each root Kraus operator $B_\mu$ equals $BC_\mu$ for some $C_\mu\in\A$. The restriction of $C_\mu$ to $H_1$ acts by its constant coefficient both on the vacuum line and on the quotient. Its radical part lowers $E$ into the vacuum. Consequently all $B_\mu$ preserve $H_1$, with blocks in the splitting $\C\ket{\vac}\oplus E$ of the form
\[
 B_\mu|_{H_1}=\begin{pmatrix}c_\mu&\ell_\mu\\0&c_\mu T\end{pmatrix}
\]
for row functionals $\ell_\mu$. Although the $\ell_\mu$ need not vanish individually, the compression of $\sum_\mu B_\mu^*B_\mu=I$ gives
\begin{equation}\label{eq:TP}
 \sum_\mu |c_\mu|^2=1,\quad
 \sum_\mu \overline{c_\mu}\ell_\mu=0,\quad
 T^*T+\sum_\mu \ell_\mu^*\ell_\mu=I_E.
\end{equation}
The compression is legitimate because no $B_\mu$ maps $H_1$ out of itself. Hence $T^*T\leq I_E$. Applying the Kraus sum to $\ket{v}\bra{\vac}$ gives $\ket{Tv}\bra{\vac}$ exactly: the first two identities in \eqref{eq:TP} remove the common scalar and the vacuum term. In the displayed endpoint Kraus family only the no-loss operator $R$ is nonzero on the vacuum, for which $R\ket{\vac}=\ket{\vac}$ and $R\ket{j}=e^{-\gamma_{\pi(j)}/2}\ket{\pi(j)}$. Taking the $m$th power on the invariant coherence space proves \eqref{eq:power}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write the contraction as $T=\diag(t_i)P_\sigma$ with its weights at the output. Monomiality and invertibility give $t_i\ne0$. Contractivity gives $|t_i|\leq1$. For a vector $u$, conjugation by $P_\sigma$ takes $\diag(u)$ to $\diag(P_\sigma u)$. The permutation of $T^m$ is therefore $\sigma^m$ and its $i$th output weight is $\prod_{h=0}^{m-1}t_{\sigma^{-h}(i)}$. Comparison with \eqref{eq:power} gives $\sigma^m=\pi$ and, on putting $x_i=-\log |t_i|^2$, exactly \eqref{eq:criterion} with $x\geq0$.

Conversely, given a feasible pair, take the product-loss router $G=\Phi_{x,\sigma}$. Conjugating a product loss by the site permutation permutes its output parameters by $P_\sigma$. Thus \eqref{eq:losscomp} gives $G^m=\Phi_{S_{\sigma,m}x,\sigma^m}=\Phi_{\gamma,\pi}$. No phases have to be recovered in this direction. A zero entry of $x$ simply makes the corresponding local root channel the identity.
\end{proof}

\section{Root orders on a cycle}\label{sec:orders}
For uniform losses $\gamma=g\mathbf1$, $g>0$, the vector $x=(g/m)\mathbf1$ works for every permutation root. In this case even allowing CP roots without trace preservation does not enlarge the set of orders. Indeed, Lemma~\ref{lem:words} gives $B^m=Rb$ with $b\in\A$ a unit. Since $\A$ is commutative, conjugation by $B^m$ agrees with conjugation by $R$ on $\A$. On $\J/\J^2$ their permutation parts are $\sigma^m$ and $\pi$, respectively, by Lemma~\ref{lem:mono} and \eqref{eq:coset}. Hence $\sigma^m=\pi$ already for CP roots; for uniform loss the explicit CPTP construction suffices. This does not replace the trace-preservation argument for the nonnegative heterogeneous schedule. A nonidentity $\pi$ then certainly has a forbidden order: every site permutation raised to $\operatorname{lcm}(1,\ldots,N)$ is the identity. For a full cycle the answer is more precise.

\begin{corollary}[Uniform cycle]\label{cor:uniform}
If $\pi$ is a single $N$-cycle and the losses are uniform, a CPTP $m$th root exists if and only if $\gcd(m,N)=1$. In particular the three-qubit uniformly damped three-cycle has no CPTP cube root.
\end{corollary}
\begin{proof}
Every $\sigma$ with $\sigma^m=\pi$ commutes with $\pi$. A commuting permutation is completely determined by its value on any one site and equals $\pi^k$ for some $k$. Hence the condition becomes $km\equiv1\pmod N$. Conversely such a $k$ gives a permutation root, and the uniform loss schedule supplies the channel.
\end{proof}

\begin{proposition}[Nonuniform cycle]\label{prop:bound}
Let $\pi$ again be a single $N$-cycle and let
$\Delta=\max_i\gamma_i-\min_i\gamma_i>0$. If a CPTP $m$th root exists, then $\gcd(m,N)=1$ and
\begin{equation}\label{eq:bound}
 m\leq\frac{\sum_i\gamma_i}{\Delta}.
\end{equation}
\end{proposition}
\begin{proof}
As in Corollary~\ref{cor:uniform}, the permutation root must be $\pi^k$ with $km\equiv1\pmod N$, hence itself a full cycle. Write $m=qN+r$, $0\leq r<N$, and $s=\sum_i x_i$. In coordinate $i$ the sum $S_{\sigma,m}x$ equals $qs$ plus the sum of $r$ distinct entries of $x$. This remainder lies in $[0,s]$ since $x\geq0$. Therefore $\Delta\leq s$. Summing all coordinates of $S_{\sigma,m}x=\gamma$ gives $ms=\sum_i\gamma_i$.
\end{proof}

The bound is an upper cutoff, not a formula for the largest allowed order. For a full cycle, once $\sigma^m=\pi$ holds the real allocation is unique. In fact $(I-P_\sigma)S_{\sigma,m}=I-P_\pi$. Thus a vector in the kernel of $S_{\sigma,m}$ is constant on the full cycle and is multiplied by $m$ by $S_{\sigma,m}$; it must be zero. The square schedule matrix is therefore invertible. An order below the cutoff can still fail if its unique allocation has a negative entry. For $(123)$ and $m=2$, the only possible route is $(132)$. With our output convention the three equations are $\gamma_1=x_1+x_2$, $\gamma_2=x_2+x_3$, $\gamma_3=x_3+x_1$. Thus
\begin{equation}\label{eq:triangle}
 x=\tfrac12(\gamma_1-\gamma_2+\gamma_3,\;
             \gamma_1+\gamma_2-\gamma_3,\;
            -\gamma_1+\gamma_2+\gamma_3).
\end{equation}
The square root exists precisely when the three logarithmic losses satisfy the triangle inequalities. Equality in one inequality is allowed.

\paragraph{Exactly two nontrivial orders.}
Take $\gamma=(1,1,8/5)$ on $(123)$. Proposition~\ref{prop:bound} gives $m\leq 6$. Orders $3,6$ fail coprimality. For each of the other nontrivial possibilities the permutation condition determines the route and the equality constraint determines $x$:
\begin{center}
\begin{tabular}{@{}ccll@{}}\toprule
Order & Root route & Logarithmic output losses $x$ & CPTP root?\\\midrule
2 & $(132)$ & $(4/5,\;1/5,\;4/5)$ & Yes\\
4 & $(123)$ & $(1/10,\;1/10,\;7/10)$ & Yes\\
5 & $(132)$ & $(11/25,\;-4/25,\;11/25)$ & No\\\bottomrule
\end{tabular}
\end{center}
For $m=4$, each coordinate is $s+x_i$ with $s=(\sum_i\gamma_i)/4=9/10$. For $m=5$, the full traversal contributes $s=18/25$ at every site, leaving a two-step allocation of $\gamma-s\mathbf1$. Formula~\eqref{eq:triangle} gives the negative middle entry displayed above. The admissible orders greater than one are therefore exactly $2$ and $4$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.97\linewidth]{figures/schedules.pdf}
\caption{The unique real allocations for $\gamma=(1,1,8/5)$ at the three candidate nontrivial orders that pass both the cutoff and the permutation test. In the third panel the hatched bar lies below zero: the equality constraint has a solution, but no physical schedule does. All panels use the same vertical scale.}\label{fig:schedules}
\end{figure}

\paragraph{No nontrivial order.}
For $\gamma=(3,1,1)$, the upper bound is $5/2$. The only candidate is $m=2$, and $3>1+1$. An exact separating row is $y^\top=(-1/2,1/2,1/2)$. With $S=I+P_{(132)}$, one has $y^\top S=(0,0,1)$ but $y^\top\gamma=-1/2$. This rules out every nonnegative allocation, and hence every same-register CPTP square root. The certificate separates a cone of structured loss parameters. It is not a bound on general perturbations of a many-body channel.

\section{Two controls on the hypotheses}\label{sec:controls}
\paragraph{Different ranks at root and endpoint.}
On four qubits choose $\sigma=(1234)$ and root losses $x=(1,0,1,0)$. At order two,
\[
 \sigma^2=(13)(24),\qquad (I+P_\sigma)x=(1,1,1,1).
\]
A lossy qubit has two independent Kraus operators in \eqref{eq:kraus}, whereas the identity requires just one. Taking tensor products and multiplying on the right by a unitary preserves independence of the indicated Kraus family. The root has Choi rank four and its square has Choi rank sixteen. Neither invertibility of a root Kraus operator nor stabilization after reaching the endpoint entails equality of ranks at the first two steps.

\paragraph{The restricted three-cycle does have a cube root.}
On $H_1=\C\ket{\vac}\oplus E$, uniform attenuation with survival $\eta$ restricts to the channel with Kraus operators
\[
  D_\eta=\ket{\vac}\bra{\vac}+\sqrt\eta\,I_E,\qquad
  L_j=\sqrt{1-\eta}\,\ket{\vac}\bra{j}\quad (1\leq j\leq N),
\]
where $I_E$ denotes the projection onto $E$ here. In blocks
$\left(\begin{smallmatrix}u&v^*\\w&C\end{smallmatrix}\right)$, this channel sends $u$ to $u+(1-\eta)\operatorname{tr} C$, multiplies the off-diagonal blocks by $\sqrt\eta$, and sends $C$ to $\eta C$. It therefore commutes with conjugation by $1\oplus V$ for \emph{every} unitary $V$ on $E$. Its survival parameters multiply under composition.

As a control, specialize the known restricted-input realization \cite[Sec.~9.3, Eq.~(71)]{gladden} to one excitation. On three sites take any unitary cube root $V$ of $P_{(123)}$, obtainable by spectral calculus. Compose conjugation by $1\oplus V$ with survival $\eta^{1/3}$ on $H_1$. Its cube is precisely the restriction of the uniformly lossy three-cycle. This does not contradict Corollary~\ref{cor:uniform}. A unitary cube root can mix elementary excitations on the restricted space; Lemma~\ref{lem:mono} applies only after identifying the lowering algebra on the \emph{full} finite tensor product. A model with unbounded bosonic levels is also different: uniform loss commutes with passive linear optics in that setting \cite[Sec.~II.C]{osz}. No conclusion for that model is asserted here.

\paragraph{Finite checks.}
The accompanying calculation enumerates the permutation and linear feasibility tests with exact rational arithmetic for the displayed examples. It also compares full-cycle permutation existence to coprimality for $2\leq N\leq5$ and $1\leq m\leq12$. A second check builds the complete quantum superoperators in five feasible cases (qubits and qutrits, orders $2$, $3$ or $4$). The largest Frobenius residual in the channel-power equation was below $1.2\times10^{-15}$. For the four-qubit example the computed word dimensions were $1,4,16,16,16$ at lengths zero through four. On the four-dimensional restricted three-site space the coherent cube root gave a power residual below $3\times10^{-15}$. These floating calculations test the construction and the distinction between full and restricted inputs. The nonexistence results follow from the proofs, not from a numerical search for a general channel root.

The reduction requires a strictly positive, finite output loss at every site, equal finite ladder dimensions, and exact channel equality. At a lossless site some jump monomials disappear; at complete erasure the no-loss operator is singular. Neither case, nor a thermal or uncertain endpoint, is covered by substitution into the criterion.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begingroup\small
\begin{thebibliography}{10}
\setlength{\itemsep}{2pt plus 1pt}
\bibitem{bhat} B. V. R. Bhat, R. Hillier, N. Mallick and Vijaya Kumar U, Roots of completely positive maps, \emph{Linear Algebra Appl.} \textbf{587} (2020), 143--165. \arx{1812.08123}.
\bibitem{cuevas} G. De las Cuevas, N. Schuch, D. P\'erez-Garc\'ia and J. I. Cirac, Continuum limits of matrix product states, \emph{Phys. Rev. B} \textbf{98} (2018), 174303. \arx{1708.00880}.
\bibitem{gladden} M. Gladden, Autonomous obstructions to independently noisy quantum routing, \hxm{2612.07084v1} (2026).
\bibitem{gladden2} M. Gladden, Autonomous gates after independent amplitude damping, \hxm{2612.08181v1} (2026).
\bibitem{diaz} R. D\'iaz, A. Liendo, G. Manzano-Flores and A. Regeta, The automorphism groups of zero-dimensional monomial algebras, \arx{2408.02197v3}.
\bibitem{pg} D. P\'erez-Garc\'ia, F. Verstraete, M. M. Wolf and J. I. Cirac, Matrix product state representations, \emph{Quantum Inf. Comput.} \textbf{7} (2007), 401--430. \arx{quant-ph/0608197}.
\bibitem{sanz} M. Sanz, D. P\'erez-Garc\'ia, M. M. Wolf and J. I. Cirac, A quantum version of Wielandt's inequality, \emph{IEEE Trans. Inform. Theory} \textbf{56} (2010), 4668--4673. \arx{0909.5347}.
\bibitem{tam} B.-S. Tam and P.-R. Huang, Nonnegative square roots of matrices, \emph{Linear Algebra Appl.} \textbf{498} (2016), 404--440. \href{https://doi.org/10.1016/j.laa.2015.11.011}{doi:10.1016/j.laa.2015.11.011}.
\bibitem{mcp} J. J. McDonald and P. Paparella, Matrix roots of imprimitive irreducible nonnegative matrices, \emph{Linear Algebra Appl.} \textbf{498} (2016), 244--261. \href{https://doi.org/10.1016/j.laa.2015.06.005}{doi:10.1016/j.laa.2015.06.005}. \arx{1407.4487}.
\bibitem{loss} J. S. Ivan, K. K. Sabapathy and R. Simon, Operator-sum representation for bosonic Gaussian channels, \emph{Phys. Rev. A} \textbf{84} (2011), 042311. \arx{1012.4266}.
\bibitem{osz} M. Oszmaniec and D. J. Brod, Classical simulation of photonic linear optics with lost particles, \emph{New J. Phys.} \textbf{20} (2018), 092002. \arx{1801.06166}.
\bibitem{ding} J. Ding and N. H. Rhee, When a matrix and its inverse are nonnegative, \emph{Missouri J. Math. Sci.} \textbf{26} (2014), 98--103. \href{https://doi.org/10.35834/mjms/1404997113}{doi:10.35834/mjms/1404997113}.
\bibitem{pouyanne} N. Pouyanne, On the number of permutations admitting an $m$-th root, \emph{Electron. J. Combin.} \textbf{9}, R3. \href{https://doi.org/10.37236/1620}{doi:10.37236/1620}.
\bibitem{choisuh} S. Choi and D. Y. Suh, Strong cohomological rigidity of a product of projective spaces, \emph{Bull. Korean Math. Soc.} \textbf{49} (2012), 761--765. \arx{0912.4791}.
\bibitem{choischwarz} M.-D. Choi, A Schwarz inequality for positive linear maps on $C^*$-algebras, \emph{Illinois J. Math.} \textbf{18} (1974), 565--574. \href{https://doi.org/10.1215/ijm/1256051007}{doi:10.1215/ijm/1256051007}.
\bibitem{rahaman} M. Rahaman, Multiplicative properties of quantum channels, \arx{1701.06205v4} (2017).
\bibitem{jaques} S. Jaques and M. Rahaman, Spectral properties of tensor products of channels, \arx{1710.00427v3} (2018).
\bibitem{seif} S. Seifnashri and S.-H. Shao, Non-invertible quantum cellular automata I: Microscopic definition of non-invertible symmetries, \arx{2611.22928v1} (2026).
\end{thebibliography}\endgroup
\end{document}